\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb{F}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\nn}[1]{\|#1\|}
\newcommand{\res}{\operatorname{res}}
\title{A positive proportion of polynomials over $\F_2$ are denominators of fractions with partial quotients of degree at most two}
\author{David Niedbala Giraudin\\ \small Independent researcher, France\\ \small ORCID 0009-0009-1526-1178}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $N(g)$ be the number of fractions $f/g$ over $\F_2[T]$ all of whose partial quotients have degree $1$ or $2$. Mesirov and Sweet conjectured that $N(g)>0$ for every $g$. We prove that $\sum_{\deg g=d}N(g)^2\le C\,(\sum_{\deg g=d}N(g))^2/2^d$ with $C=2.6\cdot10^6$ for all $d\ge100$; consequently, for each such $d$, at least $2^d/C$ of the $2^d$ polynomials of degree $d$ satisfy $N(g)>0$. The proof is elementary and self-contained: exponential sums over continuants, a splitting of the word, the Cauchy--Schwarz inequality on one piece and two counting lemmas, following the scheme of Bourgain--Kontorovich in the form given by Frolenkov and Kan. No spectral gap is used. A brute-force verifier for the counting lemmas is provided as an ancillary file. Nothing in this note has been checked by a third party.
\end{abstract}

\section{Statement}
Throughout, $A=\F_2[T]$. A \emph{letter} is a polynomial of degree $1$ or $2$; a \emph{word} is a finite sequence of letters, and its degree is the sum of the degrees of its letters. For a word $w=c_1\cdots c_r$ the \emph{continuant} $K(w)$ is the denominator of the continued fraction $[0;c_1,\dots,c_r]$; $W_n$ is the set of words of degree $n$ and $F_n=|W_n|=2^n\operatorname{Fib}(n+1)$ (with $\operatorname{Fib}(1)=\operatorname{Fib}(2)=1$). For $g\in A$ of degree $d$,
\[N(g)=\#\{w\in W_d:\ K(w)=g\}\]
is the number of $f$ with $\deg f<d$, $\gcd(f,g)=1$, such that all partial quotients of $f/g$ have degree $1$ or $2$. The conjecture of Mesirov and Sweet \cite{MS} (see also \cite[Ch.~4]{Mal}) asserts that $N(g)>0$ for every non-constant $g$.

\begin{theorem}\label{main} For every $d\ge 100$,
\[\sum_{\deg g=d}N(g)^2\;\le\; C\,\frac{F_d^{\,2}}{2^d},\qquad C=2.6\cdot 10^{6}.\]
\end{theorem}
\begin{corollary}\label{pp} For every $d\ge100$, at least $2^d/C$ of the $2^d$ polynomials $g$ of degree $d$ satisfy $N(g)>0$.
\end{corollary}
\begin{proof} By Cauchy--Schwarz, $F_d^2=(\sum_gN(g))^2\le\#\{g:N(g)>0\}\cdot\sum_gN(g)^2$.
\end{proof}

\paragraph{Status and context.} The proof is written in full below. The two counting lemmas (Lemmas~\ref{coin} and~\ref{M}) and their use have been checked by brute force on all admissible strata in degrees $10$ to $14$ (Section~\ref{num}). The constant $C$ is not optimised: the observed value of $2^d\sum_gN(g)^2/F_d^2$ lies between $1.257$ and $1.272$ for $6\le d\le20$. The conjecture for \emph{every} $g$ remains open; it has been verified by computer up to degree $33$ \cite{Hex}. To the author's knowledge no general result of this kind was previously known over $\F_2$ for any bound on the degrees of the partial quotients \cite[Ch.~4]{Mal}; the author has searched the literature but cannot exclude prior work.

The structure of the proof (exponential sum over the set of continuants, splitting of the word, Cauchy--Schwarz on one piece, \emph{joint} counting over the frequencies) is that of Bourgain and Kontorovich \cite{BK} in the elementary version of Frolenkov and Kan \cite{FK}, who obtain over $\mathbb Z$ a positive proportion as soon as the Hausdorff dimension $\delta$ of the alphabet exceeds $5/6$. Here the analogous quantity is $\delta=\log(2\varphi)/\log 4=0.847$, $\varphi=(1+\sqrt5)/2$.

\paragraph{Production.} The mathematical content, the computations and the writing of this note were produced by Claude (Anthropic) under the author's direction. Nothing has been checked by a third party.

\section{Notation}
$\K=\F_2((1/T))$, $|x|=2^{\deg x}$. The \emph{norm} of a vector is the maximum of the absolute values of its coordinates. For $x\in\K$, $\{x\}$ is its fractional part ($|\{x\}|<1$, $x-\{x\}\in A$) and $\nn{x}=|\{x\}|$; for a vector, $\nn{v}$ is the maximum over the coordinates. The \emph{digit} of rank $j\ge1$ of $x$ is the coefficient of $T^{-j}$; $\nn{x}<2^{-\sigma-1}$ means that the digits of rank $1,\dots,\sigma+1$ of $x$ vanish. Put $e(x)=(-1)^{\res x}$, where $\res x$ is the digit of rank $1$.
\[
M_c=\begin{pmatrix}c&1\\1&0\end{pmatrix},\quad M_w=M_{c_1}\cdots M_{c_r}=\begin{pmatrix}K(w)&K(w^-)\\K(w_f)&K(w_f^-)\end{pmatrix},\quad b_w=(1,0)M_w,\quad c_w=M_w\binom10,
\]
where $w^-$ (resp.\ $w_f$) is $w$ with its last (resp.\ first) letter removed. Thus $K(xy)=b_x\cdot c_y$. The vectors $b_w$ and $c_w$ are primitive, their first coordinate $K(w)$ is monic of degree $\deg w$, the other one has strictly smaller degree; each of them determines $w$ (continued fraction expansion).

\emph{Word counts.} $F_{a+b}\ge F_aF_b\ge\tfrac12F_{a+b}$; $F_{n-1}\le\tfrac12F_n$; $F_n\ge2^n\varphi^{\,n-1}$; $F_n\le 4^n$. The number of words of degree $n+1$ beginning (or ending) with a letter of degree $2$ is $4F_{n-1}\le2F_n$.

\emph{Frequencies.} $\Theta_d$ is the set of $\theta\in\K$ whose only possibly non-zero digits have rank $1,\dots,d$; $|\Theta_d|=2^d$. For $\theta\in\Theta_d$,
\[S(\theta)=\sum_{w\in W_d}e\bigl(\theta K(w)\bigr),\qquad r(\theta)=\frac{|S(\theta)|}{F_d}\le1 .\]
Since $K(w)-K(w')$ has degree $<d$ and $\sum_{\theta\in\Theta_d}e(\theta h)$ equals $2^d$ if $h=0$ and $0$ if $0\le\deg h<d$,
\begin{equation}\label{pars}
\sum_{\deg g=d}N(g)^2=\frac{1}{2^d}\sum_{\theta\in\Theta_d}|S(\theta)|^2=\frac{F_d^2}{2^d}\sum_{\theta\in\Theta_d}r(\theta)^2 .
\end{equation}
Theorem~\ref{main} is therefore equivalent to $\sum_{\theta\in\Theta_d}r(\theta)^2\le C$.

\section{Strata}
Let $D_0=\lfloor d/2\rfloor$. For $\theta\in\Theta_d$ let $p_j/q_j$ be its convergents; $|\theta-p_j/q_j|=1/(|q_j||q_{j+1}|)$ as long as $\theta\ne p_j/q_j$. Let $a/m$ be the last convergent with $\deg m\le D_0$, and $L=L(\theta)=\deg m$. Then either $\theta=a/m$, or
\[\theta=\frac am+\beta,\qquad|\beta|=2^{-L-L'},\quad L'>D_0 ,\]
where $L'$ is the degree of the denominator of the next convergent. In the second case put $k(\theta)=d-L-L'$. Since $L'\le d$ we have $k\ge -L$, and $k<d/2-L$.

\begin{lemma}\label{approx} Let $\Delta\in A$ be non-zero.
\begin{enumerate}
\item[\rm(i)] If $\deg\Delta<L$, then $\nn{\theta\Delta}\ge2^{-L}$.
\item[\rm(ii)] If $\theta\ne a/m$ and $\deg\Delta<L'$, then $\nn{\theta\Delta}\ge2^{-L'}$.
\end{enumerate}
\end{lemma}
\begin{proof} $\theta\Delta=a\Delta/m+\beta\Delta$ (with $\beta=0$ if $\theta=a/m$). In both cases $|\Delta|<2^{L'}$, so $|\beta\Delta|<2^{-L-L'}\cdot 2^{L'}=2^{-L}$. If $m\nmid\Delta$ (always the case in (i), since $\deg\Delta<L$), then $|\{a\Delta/m\}|\ge2^{-L}>|\beta\Delta|$, hence $\nn{\theta\Delta}=|\{a\Delta/m\}|\ge2^{-L}\ge2^{-L'}$. If $m\mid\Delta$ (case (ii)), $\theta\Delta\equiv\beta\Delta$ modulo $A$, $|\beta\Delta|<2^{-L}\le 1$ and $|\beta\Delta|\ge2^{L-L-L'}=2^{-L'}$.
\end{proof}

\section{The box inequality}
\begin{lemma}[box]\label{boite} Let $\sigma\ge0$, let $(v_j)_{j\in J}$ be a finite family of vectors of $\K^2$ and $(\gamma_j)$ complex numbers of modulus $\le1$. Then
\[\Bigl|\sum_{x\in W_\sigma}\sum_{j\in J}\gamma_j\,e(b_x\cdot v_j)\Bigr|^2\le F_\sigma\cdot4^{\sigma+1}\cdot\#\bigl\{(j,j')\in J^2:\nn{v_j-v_{j'}}<2^{-\sigma-1}\bigr\}.\]
\end{lemma}
\begin{proof} By Cauchy--Schwarz over $x$, the left-hand side is $\le F_\sigma\sum_{x}|\sum_j\gamma_je(b_x\cdot v_j)|^2$. The $b_x$ are pairwise distinct elements of the box $B=\{(b_1,b_2)\in A^2:\deg b_i\le\sigma\}$; we extend the sum to $B$ (non-negative terms) and expand: $\sum_{j,j'}\gamma_j\overline{\gamma_{j'}}\sum_{b\in B}e(b\cdot(v_j-v_{j'}))$. The inner sum equals $|B|=4^{\sigma+1}$ if the digits of rank $1,\dots,\sigma+1$ of both coordinates of $v_j-v_{j'}$ vanish, and $0$ otherwise.
\end{proof}

\emph{Splitting into two pieces.} Let $1\le s\le d-1$. Every $w\in W_d$ can be written uniquely as $w=xY$ where $x$ is the longest prefix of degree $\le s$; then $\deg x=s-i$ with $i\in\{0,1\}$, and if $i=1$ the first letter of $Y$ has degree $2$. Let $\mathcal Y_0=W_{d-s}$ and let $\mathcal Y_1$ be the set of words of degree $d-s+1$ beginning with a letter of degree $2$. Then
\begin{equation}\label{dec}
S(\theta)=\sum_{i\in\{0,1\}}\ \sum_{x\in W_{s-i}}\ \sum_{Y\in\mathcal Y_i}e\bigl(b_x\cdot\theta c_Y\bigr),\qquad F_d=\sum_iF_{s-i}|\mathcal Y_i| .
\end{equation}
For a set $Z\subset\Theta_d$ and $i\in\{0,1\}$ write, with $\sigma=s-i$,
\[Q_i(Z)=\#\bigl\{(\theta,Y,\theta',Y')\in(Z\times\mathcal Y_i)^2:\ \nn{\theta c_Y-\theta'c_{Y'}}<2^{-\sigma-1}\bigr\}.\]
Writing $\sum_{\theta\in Z}|S(\theta)|=\sum_\theta\gamma_\theta S(\theta)$ with $|\gamma_\theta|=1$, \eqref{dec} and Lemma~\ref{boite} give
\begin{equation}\label{base}
\sum_{\theta\in Z}|S(\theta)|\le\sum_{i\in\{0,1\}}2^{s-i+1}\sqrt{F_{s-i}\,Q_i(Z)} .
\end{equation}
In $\mathcal Y_i$ the vectors $c_Y$ are primitive, pairwise distinct, with monic first coordinate of degree $N'=d-\sigma$.

\section{First count: the corner}
\begin{lemma}[corner]\label{coin} Let $\sigma\ge N'\ge0$ with $\sigma+N'=d$, and let $C,C'\in A^2$ be primitive with monic first coordinate of degree $N'$ (the other of smaller degree). Let $\theta,\theta'\in\Theta_d$ with $\nn{\theta C-\theta'C'}<2^{-\sigma-1}$, and $\Delta=\det(C,C')$. Then:
\begin{enumerate}
\item[\rm(a)] $\nn{\theta\Delta}<2^{N'-\sigma-1}$;
\item[\rm(b)] if $C=C'$, then $\theta=\theta'$.
\end{enumerate}
\end{lemma}
\begin{proof} Write $\theta C-\theta'C'=n+\varepsilon$, $n\in A^2$, $|\varepsilon|<2^{-\sigma-1}$.
(a) $\theta\Delta=\det(\theta C-\theta'C',C')=\det(n,C')+\det(\varepsilon,C')$, and $|\det(\varepsilon,C')|\le|\varepsilon|\,2^{N'}$.
(b) With $\eta=\theta-\theta'$: $\eta C_1=n_1+\varepsilon_1$, $\eta C_2=n_2+\varepsilon_2$, so $n_1C_2-n_2C_1=\varepsilon_2C_1-\varepsilon_1C_2$ is a polynomial of absolute value $<2^{N'-\sigma-1}<1$: it vanishes. As $C$ is primitive, $n=hC$ with $h\in A$, then $(\eta-h)C_1=\varepsilon_1$ gives $|\eta-h|<2^{-\sigma-1-N'}=2^{-d-1}$. But $\eta$ has non-zero digits only in ranks $1,\dots,d$: $h=0$ and $\eta=0$.
\end{proof}

\begin{proposition}[corner]\label{pcoin} Let $L^*\ge4$ and $s=\max\bigl(\lceil(d+L^*+1)/2\rceil,\ d+1-\lfloor L^*/2\rfloor\bigr)$, assumed $\le d-1$. Let $Z\subset\Theta_d$ be such that every $\theta\in Z$ satisfies: $\nn{\theta\Delta}\ge2^{-L^*}$ for every $\Delta\ne0$ of degree $<L^*$. Then
\[\sum_{\theta\in Z}r(\theta)\le\frac{2^{s+1}\sqrt2}{\sqrt{F_d}}\;|Z|^{1/2}.\]
\end{proposition}
\begin{proof} Let $i\in\{0,1\}$, $\sigma=s-i$, $N'=d-\sigma$. By the choice of $s$: $N'\le\lfloor L^*/2\rfloor$, so $\deg\det(c_Y,c_{Y'})\le 2N'-1<L^*$; $2\sigma+1-d\ge L^*$, so $2^{N'-\sigma-1}\le2^{-L^*}$; and $\sigma\ge N'$. Let $(\theta,Y,\theta',Y')$ be counted in $Q_i(Z)$. If $Y\ne Y'$, then $\Delta=\det(c_Y,c_{Y'})\ne0$ (two distinct primitive vectors with monic first coordinates of the same degree are not proportional), and Lemma~\ref{coin}(a) gives $\nn{\theta\Delta}<2^{-L^*}$, contradicting the hypothesis on $Z$. Hence $Y=Y'$, then $\theta=\theta'$ by Lemma~\ref{coin}(b). Thus $Q_i(Z)=|Z|\,|\mathcal Y_i|$, and \eqref{base} gives
$\sum_Z|S|\le2^{s+1}|Z|^{1/2}\sum_i\sqrt{F_{s-i}|\mathcal Y_i|}\le2^{s+1}|Z|^{1/2}\sqrt{2F_d}$.
\end{proof}
By Lemma~\ref{approx}, the hypothesis on $Z$ holds with $L^*=L$ if $L(\theta)=L$ for all $\theta\in Z$, and with $L^*=L'$ if all $\theta\in Z$ have the same next convergent degree $L'$.

\section{Second count: the major arcs}
For $L\ge0$ and $\kappa\ge3$, let $P(L,\kappa)$ be the set of $\theta\in\Theta_d$ with $L(\theta)=L$ and $k(\theta)=\kappa$, that is $|\theta-a/m|=2^{-(d-\kappa)}$. Let $P(L,2)$ be the set of $\theta$ with $L(\theta)=L$ and: $\theta=a/m$ or $k(\theta)\le2$, that is $|\theta-a/m|\le2^{-(d-2)}$. We have $|P(L,\kappa)|\le2^{2L+\kappa+1}$.

\begin{lemma}[common prefix]\label{prefixe} Let $Y\ne Y'$ be two words of the same degree $N'$ whose longest common prefix has degree $j_c$. Then $\deg\det(c_Y,c_{Y'})\ge2(N'-j_c)-4$.
\end{lemma}
\begin{proof} $Y=\Pi U$, $Y'=\Pi U'$, where $U,U'$ have degree $e=N'-j_c$ and first letters $u\ne u'$; $\det(c_Y,c_{Y'})=\det(c_U,c_{U'})=K(U)K(U'_f)+K(U_f)K(U')$. If $\deg u\ne\deg u'$ the two terms have degrees $2e-1$ and $2e-2$. If $\deg u=\deg u'=\delta$, writing $K(U)=uK(U_f)+K(U_{ff})$, the determinant equals $(u+u')K(U_f)K(U'_f)$ plus terms of degree $\le2(e-\delta)-1$; its degree is $2e-2\delta+\deg(u+u')\ge2e-4$.
\end{proof}

\begin{lemma}[M]\label{M} Let $L\ge0$, $\kappa\ge2$, $s=2L+\kappa+2$, $t=\lfloor L/2\rfloor$, $j=\lfloor(\kappa-1)/2\rfloor$ if $\kappa\ge3$ and $j=0$ if $\kappa=2$. Assume $d-s\ge j+t+2$. (If $t=0$, the word $y$ below is empty.) Let $Z\subset P(L,\kappa)$. Then, for $i\in\{0,1\}$ and $N'=d-s+i$, every $(\theta',Y')\in Z\times\mathcal Y_i$ has at most $3F_{N'-j-t}$ partners $(\theta,Y)\in Z\times\mathcal Y_i$ with $\nn{\theta c_Y-\theta'c_{Y'}}<2^{-\sigma-1}$, $\sigma=s-i$. In particular $Q_i(Z)\le 9\,|Z|\,|\mathcal Y_i|^2/F_{j+t}$.
\end{lemma}
\begin{proof} Write $\theta=a/m+\beta$, $\theta'=a'/m'+\beta'$, $C=c_Y$, $C'=c_{Y'}$. We have $\sigma\ge2L+\kappa+1$ and
\[\theta C-\theta'C'=R+V,\qquad R=\frac{aC}{m}-\frac{a'C'}{m'},\qquad V=\beta C-\beta'C' .\]
\emph{Separation.} $|V|\le2^{-(d-\kappa)}2^{N'}=2^{\kappa-\sigma}<2^{-2L}$. Each coordinate of $R$ is a fraction with denominator $mm'$, so its fractional part is zero or of absolute value $\ge2^{-2L}$. If $\{R_\nu\}\ne0$ for some coordinate $\nu$, then $|\{R_\nu\}+V_\nu|=|\{R_\nu\}|\ge2^{-2L}\ge2^{-\sigma-1}$, a contradiction. Hence
\[\text{(R)}\ \ R\in A^2,\qquad\qquad\text{(B)}\ \ |\beta C-\beta'C'|<2^{-\sigma-1}.\]
\emph{Consequence of (R).} $am'C\equiv a'mC'\pmod{mm'}$, so $m\mid am'C_\nu$ for $\nu=1,2$; as $C$ is primitive and $\gcd(a,m)=1$, $m\mid m'$; likewise $m'\mid m$, so $m=m'$ and
\begin{equation}\label{cong}
aC\equiv a'C'\pmod m .
\end{equation}
\emph{Consequence of (B): prefix.} Eliminating $\beta'$: $\beta\det(C,C')=\varepsilon_1C'_2-\varepsilon_2C'_1$ with $|\varepsilon|<2^{-\sigma-1}$, hence $|\beta|\,|\det(C,C')|<2^{N'-\sigma-1}$. If $\kappa\ge3$, $|\beta|=2^{-(d-\kappa)}$ and $\deg\det(C,C')<2N'-1-\kappa$. If $Y\ne Y'$, Lemma~\ref{prefixe} gives $2(N'-j_c)-4<2N'-1-\kappa$, that is $j_c\ge\lfloor(\kappa-1)/2\rfloor=j$. In all cases ($Y=Y'$ included), $Y$ and $Y'$ have a common prefix of degree $\ge j$; so the shortest prefix $\pi$ of $Y$ of degree $\ge j$ is that of $Y'$: it is determined by $Y'$, and $\deg\pi\in\{j,j+1\}$. (If $\kappa=2$, $\pi$ is empty.)

\emph{Count.} Write $Y=\pi\,z\,y$ where $y$ is the longest suffix of degree $\le t$ of $Y$ deprived of $\pi$. Fix $z$. By \eqref{cong}, $a\,c_y\equiv a'\,(M_\pi M_z)^{-1}C'\pmod m$. If $(a_1,y_1)$ and $(a_2,y_2)$ are admissible for the same $z$, then $y_1,y_2$ have the same degree $\le t$, $a_1c_{y_1}\equiv a_2c_{y_2}$, so $m\mid\det(c_{y_1},c_{y_2})$; if $t\ge1$ this is a polynomial of degree $\le2t-1<L$, hence zero, whence $c_{y_1}=c_{y_2}$ and $y_1=y_2$ (if $t=0$, $y_1=y_2$ is the empty word); then $a_1\equiv a_2\pmod m$ since $c_y$ is primitive. Finally, $a/m$ and $Y$ being fixed, two values $\theta_1,\theta_2$ satisfying (B) give $|(\theta_1-\theta_2)C|<2^{-\sigma-1}$, so $|\theta_1-\theta_2|<2^{-d-1}$ and $\theta_1=\theta_2$.
The number of partners is therefore at most the number of possible $z$: $z$ has degree $e-t$, or degree $e-t+1$ and ends with a letter of degree $2$, where $e=N'-\deg\pi\le N'-j$. Hence at most $F_{N'-j-t}+4F_{N'-j-t-1}\le3F_{N'-j-t}$ partners.

\emph{Bound on $Q_i$.} $F_{N'-j-t}\le F_{N'}/F_{j+t}$. For $i=0$, $|\mathcal Y_0|=F_{N'}$. For $i=1$, $|\mathcal Y_1|=4F_{N'-2}$ and $F_{N'}/(4F_{N'-2})=\operatorname{Fib}(N'+1)/\operatorname{Fib}(N'-1)\le3$. In both cases the number of partners is $\le 9|\mathcal Y_i|/F_{j+t}$.
\end{proof}

\begin{proposition}[major arcs]\label{pM} Under the hypotheses of Lemma~\ref{M}, for every $Z\subset P(L,\kappa)$,
\[\sum_{\theta\in Z}r(\theta)\le\frac{3\cdot2^{s+1}}{\sqrt{F_{s-1}F_{j+t}}}\,|Z|^{1/2}\le A_{L,\kappa}\,|Z|^{1/2},\qquad A_{L,\kappa}^2=2713\,\rho_1^{\,L}\rho_2^{\,\kappa},\]
with $\rho_1=2^{3/2}\varphi^{-5/2}=0.8494$ and $\rho_2=2^{1/2}\varphi^{-3/2}=0.6872$.
\end{proposition}
\begin{proof} By \eqref{base} and Lemma~\ref{M},
\[\sum_{\theta\in Z}|S(\theta)|\le\sum_i2^{s-i+1}\cdot3\,|Z|^{1/2}\,|\mathcal Y_i|\sqrt{\frac{F_{s-i}}{F_{j+t}}}\le\frac{3\cdot2^{s+1}\,|Z|^{1/2}}{\sqrt{F_{s-1}F_{j+t}}}\sum_iF_{s-i}|\mathcal Y_i|,\]
and $\sum_iF_{s-i}|\mathcal Y_i|=F_d$. With $F_n\ge2^n\varphi^{n-1}$, $j\ge(\kappa-2)/2$ and $t\ge(L-1)/2$: the square of the constant is $\le9\cdot2^{6.5}\varphi^{2.5}\,(2^{1.5}\varphi^{-2.5})^L(2^{0.5}\varphi^{-1.5})^\kappa$.
\end{proof}

\section{Assembly}
\begin{lemma}[level sets]\label{niv} Let $P\subset\Theta_d$ and $A>0$ be such that $\sum_{\theta\in Z}r(\theta)\le A|Z|^{1/2}$ for every $Z\subset P$. Then $\sum_{\theta\in P}r(\theta)^2\le(4I+2)A^2$, where $I=\max\bigl(0,\lceil\log_4(|P|/A^2)\rceil\bigr)$.
\end{lemma}
\begin{proof} Let $Z_0=\{r=1\}$ and $Z_\nu=\{2^{-\nu}\le r<2^{1-\nu}\}$ for $\nu\ge1$. The hypothesis gives $|Z_0|\le A^2$ and $2^{-\nu}|Z_\nu|\le A|Z_\nu|^{1/2}$, that is $|Z_\nu|\le4^\nu A^2$ and $\sum_{Z_\nu}r^2\le4A^2$. The $\theta$ with $r<2^{-I}$ contribute at most $|P|4^{-I}\le A^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}] Let $d\ge100$. We split $\Theta_d$ into three regions.

\emph{Region A: $L(\theta)\ge0.36\,d$.} For each such $L$, let $Z_L=\{\theta:L(\theta)=L\}$. Proposition~\ref{pcoin} applies with $L^*=L$ (Lemma~\ref{approx}(i)); here $s=d+1-\lfloor L/2\rfloor\le d+\tfrac32-\tfrac L2$, whence $A^2=2\cdot4^{s+1}/F_d\le104\,(2/\varphi)^d2^{-L}$. As $|Z_L|\le2^d$ and $A^2\ge 1/F_d$, Lemma~\ref{niv} applies with $I\le\tfrac32d+2$. Region A contributes at most
$(6d+10)\cdot208\cdot(2/\varphi)^d2^{-0.36d}\le(6d+10)\cdot208\cdot0.9632^{\,d}$.

\emph{Region B: $L(\theta)<0.36\,d$ and $k(\theta)\ge0.4\,d-L$.} For each stratum $\{L(\theta)=L,\ k(\theta)=k\}$, all $\theta$ have $L'=d-k-L$, with $d/2<L'\le0.6d$. Proposition~\ref{pcoin} applies with $L^*=L'$ (Lemma~\ref{approx}(ii)); here $s\le(d+L'+3)/2\le d-1$ and $A^2\le104\,(2/\varphi)^d2^{L'-d}=104\,(2/\varphi)^d2^{-(L+k)}\le104\cdot0.9368^{\,d}$. There are at most $d^2$ strata, and $I\le\frac32d+2$. Region B contributes at most $d^2(6d+10)\cdot104\cdot0.9368^{\,d}$.

\emph{Region C: $L(\theta)<0.36\,d$, and $\theta=a/m$ or $k(\theta)<0.4\,d-L$.} These $\theta$ lie in the sets $P(L,\kappa)$ with $\kappa=2$, or $3\le\kappa<0.4d-L$. The length condition of Lemma~\ref{M} holds:
\[s+j+t+2\le2.5L+1.5\kappa+4<L+0.6d+4<0.96d+4\le d .\]
We apply Lemma~\ref{niv} with $A=A_{L,\kappa}$ (Proposition~\ref{pM}): as $\rho_1,\rho_2\ge\tfrac12$, $A^2\ge2^{-(L+\kappa)}$; with $|P(L,\kappa)|\le2^{2L+\kappa+1}$ we get $|P|/A^2\le2^{3L+2\kappa+1}$, whence $I\le1.5L+\kappa+2$ and $4I+2\le6L+4\kappa+10$. Region C contributes at most
\[2713\sum_{L\ge0}\sum_{\kappa\ge2}(6L+4\kappa+10)\,\rho_1^{\,L}\rho_2^{\,\kappa}\ \le\ 1.65\cdot10^{6}.\]
For $d\ge100$ the contributions of A and B are decreasing in $d$ and are at most $3\cdot10^3$ and $9.3\cdot10^5$. In total $\sum_{\theta\in\Theta_d}r(\theta)^2\le2.6\cdot10^6$, and we conclude by \eqref{pars}.
\end{proof}

\begin{remark}[scope] Region C requires $\psi^{5/2}>16$, where $\psi$ is the growth rate of the number of words; for letters of degree $1$ and $2$, $\psi=2\varphi$ and $\psi^{5/2}=18.8$. For letters of degree $1$ only, $\psi=2$ and the condition fails; for the proportion of polynomials over $\F_2$ of positive orthogonal multiplicity (all partial quotients of degree $1$) see \cite{OM}.
\end{remark}

\section{Numerical checks}\label{num}
Ancillary file: \texttt{VERIF\_proportion\_positive.py} (pure Python, self-contained, no argument; about one to two minutes).
\begin{itemize}
\item Lemma~\ref{M}: the per-element bound was checked on the admissible strata of degrees $12$, $13$, $14$ ($28$ strata in the ancillary verifier, two classes $i\in\{0,1\}$ each), without exception.
\item Proposition~\ref{pcoin}: the count $Q_i(Z)$ equals $|Z||\mathcal Y_i|$ exactly in all tested cases, degrees $10$ to $15$: $12$ cases with $L^*=L$, $103$ strata with $L^*=L'$.
\item The ratio $2^d\sum_gN(g)^2/F_d^2=\sum_\theta r(\theta)^2$: $1.2722$ ($d=6$), $1.2641$ ($d=10$), $1.2583$ ($d=14$), $1.2574$ ($d=16$), $1.2570$ ($d=18$), $1.2568$ ($d=20$).
\item Propositions~\ref{pcoin} and~\ref{pM}: the inequalities $\sum_{\theta\in Z}r(\theta)\le A|Z|^{1/2}$, with their exact constants, were compared with the true sums for $d=13$ to $16$, for $Z$ each stratum and each of its level sets; the ratio left/right never exceeds $0.051$.
\end{itemize}
These computations test the statements in small degree; they are not part of the proof.

\end{document}